\documentclass[11pt,a4paper]{article}
\usepackage[width=155mm,height=241mm,centering,footskip=13mm]{geometry}
\usepackage{lmodern}
\usepackage{amsmath,amsthm,amssymb,mathtools}
\usepackage{microtype,booktabs,tikz}
\usepackage[font=small,labelfont=bf,labelsep=space]{caption}
\usepackage{hyperref}
\definecolor{ink}{RGB}{22,55,86}
\definecolor{sea}{RGB}{0,94,95}
\hypersetup{
  pdftitle={Exact GHZ Distillation on a Bell-Pair Cycle and a Strict Separation from the Closure of LOCC},
  pdfauthor={Jiankun Su},
  pdfsubject={Heralded multipartite entanglement distillation},
  pdfkeywords={GHZ distillation, separable operations, LOCC, quantum networks},
  colorlinks=true,linkcolor=ink,citecolor=sea,urlcolor=sea,
  bookmarksnumbered=true,bookmarksopen=true,pdfstartview=FitH
}
\allowdisplaybreaks[1]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{remark}
\newtheorem*{remark}{Remark}

\title{\LARGE\bfseries Exact GHZ Distillation on a Bell-Pair Cycle\\[3pt]
  and a Strict Separation from the Closure of LOCC}
\author{Jiankun Su\\[2pt]
  \small Independent Researcher, Kunming, China}
\date{}

\begin{document}
\maketitle
\vspace{-1.2em}
\begin{abstract}
Four parties share two maximally entangled pairs of local dimension
$p$ on each edge of a cycle. They seek three copies of the four-party
Greenberger--Horne--Zeilinger (GHZ) state of the same local dimension,
with a common flag certifying exact success. For every integer
$p\ge2$ we prove that the optimal success probability under
trace-preserving separable instruments is $(p^4-1)/(p^5-1)$.
Replacing just one edge by maximally mixed noise gives the converse.
To attain the bound we take products of local tables for dimension
two and for odd prime powers, then complete the instrument in the
full dimension. Equality
forces distinct structures on the success and failure records in
every product Kraus representation. These structures are incompatible
with the intermediate measurements required by local operations and
classical communication (LOCC). We prove a strict separation even
for the closure of finite-round LOCC. If $s$ is the probability
of reporting success and $\ell$ is the unnormalized weight orthogonal
to the target on that branch, every instrument in this closure
satisfies $s-4\ell\le(p^4-1)/(p^5-1)-\nu(p)$ for an explicit
$\nu(p)>0$. A finite-round protocol achieves $p^{-2}$, which is
optimal over all separable continuations after its first three
measurements and corrections.
\end{abstract}

\section{Introduction}\label{sec:intro}

How often can a network produce a prescribed entangled state if it
may announce failure? Consider a cycle of four laboratories. Each
link carries two $p$-dimensional Bell pairs, and the laboratories
want three four-party GHZ states of the same local dimension. Every
bipartition has enough Schmidt rank. Even the smallest cut crosses
four pairs, whereas the target has Schmidt rank $p^3$ across every
nontrivial cut. Yet the task cannot succeed with certainty. We ask
for the best probability of \emph{heralded} exact conversion.

The distinction between separable operations (SEP) and local
operations and classical communication (LOCC) matters here. A
separable instrument prescribes product Kraus operators for the
outcomes, subject to a single completeness relation. An LOCC
protocol must also specify who acts next and how each partial
history can be completed. We will see that these intermediate
constraints impose a strictly positive cost in success probability,
even when the number of communication rounds has no fixed bound.

Write $P_{\mathsf C}$ for the supremum of exact success probabilities
in a class $\mathsf C$ of instruments. For eight qubit Bell pairs,
\begin{equation}\label{eq:example}
  \frac14 \ \le\ P_{\overline{\mathrm{LOCC}}}
     \ \le\ \frac{15}{31}-\nu(2)
     \ <\ P_{\mathrm{SEP}}=\frac{15}{31},
  \qquad \nu(2)>2.57\times10^{-8}.
\end{equation}
The small number here is a certified lower bound on the gap.
Determining the optimal LOCC probability remains open.

\subsection{Background and contribution}

The planar cost in \emph{Arithmetic tensor geometry} \cite{ATG}
motivates the example. A shared index of size $d$ contributes
the half-perimeter of the convex hull of its sites
times $\log_2 d$. At the corners of a unit square the eight pairs
cost $8\log_2 p$ and the three common indices cost $6\log_2 p$.
Neither this cost comparison nor any bipartite Schmidt-rank
test rules out deterministic conversion.

The partition into four individual laboratories gives the opposite
answer for deterministic conversion. For networks of independent
pure edges the asymptotic GHZ yield is the minimum over partitions
of the crossing entropy divided by the number of blocks minus one.
See Shekhar and Elkouss \cite[Eq.~(14)]{SE} and Ishihara, Roga
and Takeoka \cite[Theorem~2]{IRT}. Here a partition into
$k=2,3,4$ blocks cuts at least $k$ edges, with equality for
consecutive blocks. The minimum is $\tfrac83\log_2 p$, strictly
less than the $3\log_2 p$ required. A deterministic protocol could
be repeated independently and would exceed that rate. This
obstruction is independent of the placement of the laboratories.

The strong converse of Shekhar and Elkouss \cite[Theorem~2.2]{SE}
bounds the unconditional squared overlap by $p^{-1/3}$ for one
instance. Their branchwise estimate \cite[Eq.~(118)]{SE} implies
the stronger bound $1/p$ for heralded exact success by comparison
with the maximally mixed input.
We derive this implication in Section~\ref{sec:upper}. Retaining a
spanning tree of Bell edges in the comparison preserves the success
estimate and raises the minimum weight of failure. The improvement
from $1/p$ to $(p^4-1)/(p^5-1)$ is sharp.

The distinction between SEP and LOCC has appeared in the success
probabilities of W-state distillation \cite{CCL} and in deterministic
pure-state transformations \cite{HSK}. Cycle networks and the
number of rounds needed for distillation have been studied in
\cite{SK,LGC}. The present target is fixed, all four parties must
receive their systems, and we optimize over complete two-outcome
instruments. Our converse also covers sequences whose success
outputs become exact only in the limit.

We use two ways of analyzing this limit. First we characterize the
local effects forced by equality. At a suitable intermediate
conditional probability of failure, no mixture of these effects
can be a product across parties. Second, we quantify the obstruction
by controlling how far individual output rows can deviate from
rank-one matrices or normalized unitaries. Both arguments use the
fact that a prefix of an LOCC protocol has a product effect. This
connects our approach to interpolation in state discrimination
\cite{CLMO} and to Cohen's continuous product paths for approximating
instruments \cite[Theorem~3]{Cohen}. The quantitative argument
gives one separating functional for all protocols, independently
of their product Kraus decompositions.

\section{The task and the main theorem}\label{sec:model}

Label the vertices $A,B,D,C$ in cyclic order (Fig.~\ref{fig:ring})
and put $E=\{AB,BD,DC,CA\}$. For an integer $p\ge2$ set
\[
    q=p^2,\qquad L=p^3,\qquad N=q^4.
\]
Combining the two pairs on each edge by a local relabeling gives the
input and target vectors
\begin{equation}\label{eq:states}
 \lvert \Omega\rangle=\bigotimes_{e\in E}\lvert \Phi_q\rangle_e,\qquad
 \lvert \Phi_q\rangle=\frac1{\sqrt q}\sum_{j=1}^q\lvert j,j\rangle,\qquad
 \lvert G\rangle=\frac1{\sqrt L}\sum_{u=1}^L\lvert u,u,u,u\rangle.
\end{equation}
Relabeling $u$ by a triple identifies $\lvert G\rangle$ with three copies of
the $p$-dimensional GHZ state. Each party has input
$\mathcal H_i=\mathbb{C}^q\otimes\mathbb{C}^q$ and output $\mathcal K_i=\mathbb{C}^L$. The total input
dimension is $N^2$. Write $\Omega=\lvert \Omega\rangle\!\langle \Omega\rvert$, $P_e=\lvert \Phi_q\rangle\!\langle \Phi_q\rvert_e$
and $\Gamma=\lvert G\rangle\!\langle G\rvert$.

A two-outcome instrument $\mathcal I=(\mathcal I_+,\mathcal I_-)$ consists of completely
positive maps whose sum is trace preserving. The flag is common to
the parties. All local corrections are included in the maps. The
failure output is unrestricted. Local ancillary systems may be
prepared and discarded. No extra entangled state, catalyst, or
quantum channel is supplied. Put
\begin{equation}\label{eq:sl}
  \sigma=\mathcal I_+(\Omega),\qquad s=\operatorname{Tr}\sigma,\qquad
  \ell=\operatorname{Tr}[(\mathbf{1}-\Gamma)\sigma],\qquad
  \mathcal W(\mathcal I)=s-4\ell=4\operatorname{Tr}(\Gamma\sigma)-3\operatorname{Tr}\sigma.
\end{equation}
The success output is subnormalized. Exactness means
$\sigma=s\Gamma$, equivalently $\ell=0$, including $s=0$.
For $s>0$ the conditional squared overlap is $1-\ell/s$.

In $\mathrm{SEP}$ each map admits a Kraus representation by products of
local operators. Write $\mathrm{LOCC}_{\mathrm{fin}}$ for the union of finite-round
LOCC instruments and $\overline{\mathrm{LOCC}}$ for its closure on these fixed spaces
with these two flags. We use trace-norm convergence of each Choi
matrix. All norms defining this finite-dimensional topology are
equivalent. In particular, $s$, $\ell$ and $\mathcal W$ are continuous.
For any class $\mathsf C$ define
\[
 P_{\mathsf C}=\sup\{s(\mathcal I): \mathcal I\in\mathsf C,\ \ell(\mathcal I)=0\}.
\]
Thus $P_{\overline{\mathrm{LOCC}}}$ allows arbitrary errors along an approximating
sequence provided the limiting instrument is exact.

\begin{theorem}\label{thm:main}
Let $p\ge2$ be an integer and put $s_\ast=(p^4-1)/(p^5-1)$.
For the conversion in \eqref{eq:states}, every separable instrument
satisfies $\mathcal W(\mathcal I)\le s_\ast$. There is an explicit $\nu(p)>0$,
given in \eqref{eq:nu}, such that
\begin{equation}\label{eq:sep-functional}
       \mathcal W(\mathcal I)\le s_\ast-\nu(p)
       \qquad\text{for every }\mathcal I\in\overline{\mathrm{LOCC}} .
\end{equation}
A separable instrument with finitely many product Kraus operators
attains $s_\ast$ with $\ell=0$. A finite-round LOCC protocol attains
$p^{-2}$ with $\ell=0$. Consequently,
\begin{equation}\label{eq:main}
  p^{-2}\le P_{\mathrm{LOCC}_{\mathrm{fin}}}\le P_{\overline{\mathrm{LOCC}}}
  \le s_\ast-\nu(p)<s_\ast=P_{\mathrm{SEP}}.
\end{equation}
\end{theorem}

In particular, a sequence of LOCC protocols with $s\to s_\ast$
must have $\liminf\ell\ge\nu(p)/4$. This assertion concerns a fixed
input dimension. It does not imply a separation of asymptotic
distillation rates or of their error exponents.

\section{Comparing the cycle with a forest}\label{sec:upper}

\subsection{Weights for product records}\label{sub:records}

Refine both flags into product Kraus operators. A \emph{record}
is one nonzero operator $K=\bigotimes_{i=1}^4 K_i$ with its flag.
Normalize the factors and define
\begin{equation}\label{eq:rho}
 W_i=\frac{K_i}{\lVert K_i\rVert_{\mathrm F}},\qquad
 \rho_i=W_i^\dagger W_i,\qquad
 \rho=\bigotimes_i\rho_i,\qquad
 \pi(K)=\frac{\lVert K\rVert_{\mathrm F}^2}{N^2}.
\end{equation}
Here $\lVert \cdot\rVert_{\mathrm F}$ is the Frobenius norm. The trace-one operator
$\rho$ is the effect of the record divided by its trace.
The probability $\pi(K)$ is computed on the maximally mixed input
$\mathbf{1}/N^2$. We use $\mathbb{E}$ and $\mathbb{P}$ for this law and $S,F$ for the
indicators of the two flags, with $S+F=1$. In particular,
\begin{equation}\label{eq:mean}
    \mathbb{E}\rho=\mathbf{1}/N^2.
\end{equation}
Records annihilating $\lvert \Omega\rangle$ still have positive $\pi(K)$
and appear in \eqref{eq:mean}. Such records can be essential in
separable transformations \cite{HE}.

For $R\subseteq E$ let
\[
   \omega_R=\bigotimes_{e\in R}P_e\ \otimes
        \bigotimes_{e\notin R}\frac{\mathbf{1}_e}{q^2},
   \qquad f_R(\rho)=N^2\operatorname{Tr}(\omega_R\rho).
\]
The subsystems are reordered by edges or by parties as needed.
The probability of $K$ on $\omega_R$ equals $\pi(K) f_R(\rho)$.
Consequently,
\begin{equation}\label{eq:test}
      f_\varnothing=1,\qquad \mathbb{E} f_R=1,\qquad
      f=f_E,\qquad s=\mathbb{E}[Sf],\qquad 1-s=\mathbb{E}[Ff].
\end{equation}
The $f_R$ are linear on the full input operator space, a fact we
will use also at intermediate nodes of a protocol.

\begin{figure}[tb]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,
    site/.style={circle,draw=ink,fill=white,text=ink,line width=.75pt,
                 inner sep=0pt,minimum size=6.3mm,font=\small\bfseries},
    edge/.style={draw=ink,line width=.85pt},
    half/.style={draw=sea,line width=.85pt},
    el/.style={font=\small,text=ink},lab/.style={font=\small,text=sea}]
\foreach \offset/\tag in {0/0,7.1/1} {
 \begin{scope}[shift={(\offset,0)}]
  \draw[edge] (0,1.72)
    -- (3.3,1.72) node[pos=.5,above=3pt,el] {$X$}
    -- (3.3,0) node[pos=.5,right=5pt,el] {$J$};
  \draw[edge] (3.3,0)--(0,0) node[pos=.5,below=3pt,el] {$Y$};
  \ifnum\tag=0
    \draw[edge] (0,0)--(0,1.72);
    \node[el,left=6pt] at (0,.86) {$I$};
    \node[el] at (1.65,.86) {$\omega_E=\Omega$};
  \else
    \draw[half] (0,1.72)--(0,1.15) (0,0)--(0,.57);
    \foreach \h in {.57,1.15} {
      \fill[sea] (0,\h) circle (1.65pt);
      \node[lab,left=4pt] at (0,\h) {$\mathbf{1}/q$};
    }
    \node[el] at (1.65,.86) {$\omega_{E\setminus\{CA\}}$};
  \fi
  \node[site] at (0,1.72) {A};
  \node[site] at (3.3,1.72) {B};
  \node[site] at (3.3,0) {D};
  \node[site] at (0,0) {C};
 \end{scope}
}
\end{tikzpicture}
\caption{Each solid link represents one $q$-dimensional Bell pair.
The reference input on the right replaces the two ends of edge
$CA$ by independent maximally mixed systems. Both inputs are tested
against the same Kraus records. The edge labels on the left will
also index the construction in Section~\ref{sec:construct}}
\label{fig:ring}
\end{figure}

Regard a local map as a tensor with one physical output index and
one input index per incident edge. Let $Z_R$ be the tensor obtained
from the $W_i$ by summing the common index on each edge of $R$,
leaving all other input indices open. The four output indices
remain independent, ranging over all of $\{1,\ldots,L\}^4$.
Contraction is bilinear, with no complex conjugation. We take the
Euclidean norm over all open indices, including the outputs.
Normalizing the Bell vectors on the retained
edges and the mixed states on the others gives
\begin{equation}\label{eq:z}
    f_R=q^{|R|}\lVert Z_R\rVert^2,\qquad
    \Big(\bigotimes_i W_i\Big)\lvert \Omega\rangle=N^{-1/2}Z_E,\qquad
    f=N\lVert Z_E\rVert^2 .
\end{equation}
Indeed, the factors in $\operatorname{Tr}(\omega_R\rho)$ are $q^{-|R|}$ and
$q^{-2(4-|R|)}$, respectively, multiplying $\lVert Z_R\rVert^2$.
This accounts for both powers of the edge dimension in the
comparison below.

\subsection{A forest inequality}

We first allow any finite loopless multigraph with $k\ge2$
vertices, edge set $\mathcal A$ and index sizes $m_e$. Give every
vertex an arbitrary complex tensor with a common output alphabet
of size $L$. Define $Z_R$ by the same convention, with all $k$
output indices independent and no local norm restriction. For the
fully contracted tensor set
\[
    \mathcal D(Z_{\mathcal A})
    =\left(\sum_{u=1}^L
        \lvert Z_{\mathcal A}(u,\ldots,u)\rvert^{2/k}\right)^k .
\]
Only the common-label amplitudes enter this quantity.

\begin{lemma}[Forest comparison]\label{lem:forest}
For every acyclic edge set $R\subseteq\mathcal A$,
\begin{equation}\label{eq:forest}
    \mathcal D(Z_{\mathcal A})\le
    \left(\prod_{e\in R}m_e\right)\lVert Z_R\rVert^2 .
\end{equation}
Parallel edges form a cycle of length two when both are retained.
\end{lemma}

\begin{proof}
The empty-forest case follows from the graph contraction bound and
rowwise H\"older argument of Shekhar and Elkouss
\cite[Lemma~4.1 and Eq.~(118)]{SE}. The contraction bound is also
a case of Finner's inequality
\cite{Finner}, with each edge variable appearing twice.
For a direct proof, fix $u$ and let
$s_{iu}$ be the norm of row $u$ at vertex $i$. Merge vertices one
at a time, contracting all indices between the new vertex and the
merged block at once. Each step is a matrix product after reshaping,
or a tensor product when there are no shared indices. The norm of
the result is at most the product of the two Frobenius norms. Hence
$\lvert Z_{\mathcal A}(u,\ldots,u)\rvert\le\prod_i s_{iu}$, and
\[
    \mathcal D(Z_{\mathcal A})\le
       \left(\sum_u\prod_i s_{iu}^{2/k}\right)^k
       \le \prod_i\sum_u s_{iu}^2=\lVert Z_\varnothing\rVert^2 .
\]

For a forest, treat the indices outside $R$ as open local indices.
Root every tree component. Starting at the leaves, reshape the
current tensor at each nonroot vertex into a matrix whose column
index is the edge to its parent. Factor this matrix as $UB$, with
the columns of $U$ an orthonormal basis for its range. Keep $U$
at the vertex and absorb $B$ into the parent by ordinary contraction.
The new edge size is the rank $r_e\le m_e$. If a current tensor
vanishes, then $Z_R$ and $Z_{\mathcal A}$ vanish and we are done.
This is the usual orthogonalization of a tree tensor network
\cite{SDV}, allowing rank loss.

The operation preserves $Z_R$ and hence the tensor obtained by
closing all the remaining edges. Each nonroot tensor now has
squared Frobenius norm $r_e$. In the squared norm of $Z_R$, the
isometries cancel against their adjoints from the leaves inward.
Thus the product of squared root norms is $\lVert Z_R\rVert^2$,
including isolated vertices. Applying the empty-forest estimate
to this new representation gives the claim with $\prod_{e\in R}r_e$
in place of $\prod_{e\in R}m_e$.
\end{proof}

\subsection{One edge accounts for the failure probability}

Return to the cycle. Fix an edge $e$ and order the vertices
cyclically with $e$ joining the last to the first. Reshape row $u$
of $W_i$ into a $q\times q$ matrix $M_{iu}$, with the preceding
edge indexing rows and the following edge indexing columns. Then
\begin{equation}\label{eq:trace}
 Z_E(u_1,u_2,u_3,u_4)=\operatorname{Tr} M(\mathbf u),\qquad
 M(\mathbf u)=M_{1u_1}M_{2u_2}M_{3u_3}M_{4u_4}.
\end{equation}
At the same physical indices the open tensor $Z_{E\setminus\{e\}}$
is $M(\mathbf u)$. For each record define
\begin{align}
  T&=\left(\sum_{u=1}^L\lvert Z_E(u,u,u,u)\rvert^{1/2}\right)^4,
   & A_i&=\sum_{u=1}^L\lVert M_{iu}\rVert_{\mathrm{op}}^2,\label{eq:TA}\\
  x&=f/q^2, & y&= f_{E\setminus\{e\}},\qquad h=y-x .\label{eq:xy}
\end{align}
We also use $x(\rho)=N^2\operatorname{Tr}(\Omega\rho)/q^2$ for general
trace-one effects. The subscript $\mathrm{op}$ denotes the largest singular
value. The empty forest and the three-edge path give $T\le1$ and
$T\le y$. More precisely,
\begin{equation}\label{eq:A}
    T\le A_i\le1\quad(1\le i\le4),\qquad
    h=q^3\sum_{\mathbf u}
      \lVert M(\mathbf u)-q^{-1}\operatorname{Tr}(M(\mathbf u))\mathbf{1}\rVert_{\mathrm F}^2\ge0 .
\end{equation}
For the first inequality use $\lVert AB\rVert_{\mathrm F}\le\lVert A\rVert_{\mathrm{op}}\lVert B\rVert_{\mathrm F}$ on the
chosen row and its successor in the proof for the empty forest.
For the identity, $y=q^3\sum_{\mathbf u}\lVert M(\mathbf u)\rVert_{\mathrm F}^2$,
whereas $x=q^2\sum_{\mathbf u}\lvert \operatorname{Tr} M(\mathbf u)\rvert^2$.
Orthogonal projection onto scalar matrices gives the difference.

The contribution of a record to the orthogonal output weight,
before multiplying by its reference probability, is
\[
   j=N\lVert (\mathbf{1}-\Gamma)Z_E\rVert^2,\qquad \ell=\mathbb{E}[Sj].
\]
The interpolation in \cite[Eqs.~(119)--(121)]{SE} yields
\begin{equation}\label{eq:T}
              pf-3pj\le T\le pf .
\end{equation}
Indeed, put $v_u=\lvert Z_E(u,u,u,u)\rvert$. H\"older's inequality gives
$T\le L^3\sum_u v_u^2\le L^3\lVert Z_E\rVert^2=pf$ since $L^3=pN$.
In the other direction,
\[
 L^3\lvert \langle G\mid Z_E\rangle\rvert^6
 \le \left(\sum_u v_u\right)^6
 \le \left(\sum_u\sqrt{v_u}\right)^4\left(\sum_u v_u^2\right)^2
 \le T\lVert Z_E\rVert^4 .
\]
For $f>0$ this reads $T\ge pf(1-j/f)^3\ge pf-3pj$.
When $f=0$ all three terms vanish.

\begin{proposition}[Separable upper bound]\label{prop:upper}
Set $a=p-q^{-2}$. For every separable instrument,
\begin{equation}\label{eq:sepupper}
    s-\frac{3p}{a}\ell\le s_\ast .
\end{equation}
\end{proposition}
\begin{proof}
Write $\overline T=\mathbb{E}[ST]$. Use $y\ge T$ on success and $y\ge x$ on
failure. The same reference input occurs on both branches, so
\begin{equation}\label{eq:budget}
   1=\mathbb{E} y\ge\overline T+(1-s)/q^2\ge ps-3p\ell+(1-s)/q^2 .
\end{equation}
Rearranging gives \eqref{eq:sepupper}. As $3p/a<4$, this also
proves the separable bound on $\mathcal W$ in Theorem~\ref{thm:main}.
\end{proof}

For exact success one has $T=pf$ on every successful record of
positive reference probability. Using only $T\le1$ gives
$ps\le\mathbb{P}(S=1)\le1$, the $1/p$ bound described in
Section~\ref{sec:intro}. Even on failure the empty-forest estimate
gives $f\le N$ by applying the single-row contraction bound to all
output tuples and summing their squares. This would improve the
upper bound to $(N-1)/(pN-1)$. The three-edge comparison replaces
the penalty $(1-s)/N$ by $(1-s)/q^2$ while keeping the same
coefficient $p$ on exact success.

\section{Attaining the separable bound}\label{sec:construct}

The construction has two steps. We first select local basis inputs
so that the surviving terms carry a common label at all four sites.
We then add a failure operator and average over symmetries of the
input to satisfy the operator completeness relation.

\subsection{Local tables in every dimension}

Write $I,X,J,Y$ for the labels on $CA,AB,BD,DC$, respectively
(Fig.~\ref{fig:ring}). Each label has $q$ possible values. A table
at a party specifies which pairs of incident labels to keep.
An assignment $(I,X,J,Y)$ is compatible if all four parties keep
their local pairs.

\begin{lemma}\label{lem:table}
For every integer $p\ge2$ there are tables with the following
properties.
\begin{enumerate}
\item At each party, fixing the label on either incident edge leaves
exactly $p$ choices on the other edge.
\item There are $L$ compatible assignments. Restriction to any
one party maps them bijectively onto its kept pairs.
\end{enumerate}
\end{lemma}

\begin{proof}
We construct tables for factors $k$ of $p$, using $k^2$ values
per edge and $k^3$ kept pairs at each party in a factor.

\smallskip\noindent
\emph{Odd prime powers.}
Let $\mathbb{F}_k$ denote the field of order $k$. For a proper prime
power this is an extension field of the prime field. Choose a
nonsquare $\xi\in\mathbb{F}_k^\times$ and use labels
\[
 I=(u,a_0),\quad X=(t,z),\quad J=(v,d_0),\quad Y=(w,h_0)
 \quad\text{in }\mathbb{F}_k^2.
\]
The four conditions are
\begin{equation}\label{eq:field}
\begin{array}{ccl}
\toprule
\text{Party}&\text{Labels}&\text{Condition}\\
\midrule
 A&I,X&4z=4t^2+4ut-a_0\\
 B&X,J&4z=-4vt+d_0\\
 D&J,Y&4h_0=-4\xi vw-(\xi^2-\xi)v^2+\xi d_0\\
 C&Y,I&4h_0=4w^2+4uw+(1-\xi)u^2-\xi a_0\\
\bottomrule
\end{array}
\end{equation}

Hold $I,J$ fixed. Equating the two formulas for each of $4z$ and
$4h_0$, and completing the squares, gives
\begin{equation}\label{eq:discriminant}
 \begin{aligned}
  (2t+u+v)^2&=\Delta,\\
  (2w+u+\xi v)^2&=\xi\Delta,
 \end{aligned}
 \qquad \Delta=(u+v)^2+a_0+d_0 .
\end{equation}
If $\Delta\ne0$, exactly one of $\Delta$ and $\xi\Delta$ is a
square. A simultaneous solution thus requires $\Delta=0$.
Conversely, given $(u,v,a_0)$, take
$d_0=-(u+v)^2-a_0$, $t=-(u+v)/2$ and $w=-(u+\xi v)/2$.
The remaining coordinates are then uniquely determined.

Each party can recover the triple from its two labels on this
solution set. Parties $A,B$ recover the missing one of $u,v$
from $2t+u+v=0$, and $C,D$ do so from $2w+u+\xi v=0$.
The parties holding $d_0$ obtain $a_0$ from $\Delta=0$.
This proves injectivity at each party.
For fixed $I$ or $J$ the adjacent free coordinate $t$ or $w$
has $k$ choices. For fixed $X$ or $Y$, choose $u$ or $v$ freely
and solve the local equation for $a_0$ or $d_0$. Thus each table
has $k^3$ entries and the injections are surjective.

\smallskip\noindent
\emph{The binary factor.}
For $k=2$ use labels $I=(u,a_0)$, $X=(t,z)$, $J=(v,b_0)$,
$Y=(w,c_0)$ in $\mathbb{F}_2^2$. The conditions are
\begin{equation}\label{eq:binary}
\begin{array}{ccl}
\toprule
\text{Party}&\text{Labels}&\text{Condition}\\
\midrule
 A&I,X&t=u+a_0+a_0z\\
 B&X,J&t=v+b_0z\\
 D&J,Y&w=v+b_0+b_0c_0\\
 C&Y,I&w=1+u+a_0c_0\\
\bottomrule
\end{array}
\end{equation}
For either fixed label each row leaves one free bit in the other
label. Adding the equations gives
$(a_0+b_0)(1+z+c_0)=1$, so $b_0=1+a_0$ and $c_0=z$.
Conversely, choose $u,a_0,z$ freely. These values of $b_0,c_0$,
together with the equations at $A,B,C$, determine a solution.
Party $A$ sees the triple. Party $B$ knows $b_0,z,t$ and can
recover $a_0,u$. Party $C$ sees $u,a_0,c_0$, and $D$ knows
$b_0,c_0,w$ and can solve for $u$. This gives all eight entries
of each table exactly once.

\smallskip\noindent
\emph{Products.}
Factor $p=\prod_{j=1}^h k_j$ into odd prime powers and copies of
$2$. Identify each edge alphabet with $\prod_j\mathbb{F}_{k_j}^2$ and
require every component test at a party to pass. The degrees
multiply to $p$, and the compatible assignments form a Cartesian
product of size $\prod_j k_j^3=L$. Each restriction is a product
of bijections.
\end{proof}

The compatible assignments form a free diagonal in the input
support in the sense of
\cite[Definition~2.1]{VC}. The regularity in the first part of
Lemma~\ref{lem:table} will also be needed for trace preservation.
Let $\Lambda$ be the set of compatible assignments, identified
with the output alphabet, and let $b_i(\lambda)$ be the local
input at party $i$ in assignment $\lambda$. Define
\begin{equation}\label{eq:plusminus}
 W_i^+=\frac1{\sqrt L}\sum_{\lambda\in\Lambda}
          \lvert \lambda\rangle\langle b_i(\lambda)\rvert,\qquad
 W_i^-=\lvert 0\rangle\langle \Phi_q\rvert.
\end{equation}
The bra in $W_i^-$ couples the two input legs at the \emph{same}
party. The vector $\lvert 0\rangle$ is any fixed output basis vector.
Both maps have unit Frobenius norm. Denote their products by
$W^+$ and $W^-$, their effects by $\rho^\pm=(W^\pm)^\dagger W^\pm$,
and the tests on these effects by $f_R^\pm$.

\begin{lemma}\label{lem:two}
The products in \eqref{eq:plusminus} satisfy
\begin{equation}\label{eq:twotests}
    f_R^+=f_R^-=1\quad(R\subsetneq E),\qquad
    f_E^+=1/p,\qquad f_E^-=q^2.
\end{equation}
Moreover $Z_E^+=L^{-3/2}\lvert G\rangle$.
\end{lemma}
\begin{proof}
For the plus sign, choose one kept input uniformly and independently
at each party. Distinct local choices give orthogonal physical
outputs, so $\lVert Z_R^+\rVert^2$ is exactly the probability of agreement
across all edges in $R$. If $R$ is proper, it is a forest. Given
the other choices, agreement at a leaf has probability $1/q$ by
Lemma~\ref{lem:table}. Removing leaves gives $q^{-|R|}$. On the
full cycle the only terms are the $L$ common-label outputs, each
with amplitude $L^{-2}$. This gives the stated vector and
$f_E^+=N/L^3$.

For the minus sign the two local indices are equal at each party.
Every path component of a proper $R$, including an isolated
vertex, has a free common index, visible on its open legs.
There are $q^{4-|R|}$ orthogonal choices with amplitude $q^{-2}$
each. With all edges closed there are $q$ terms contributing to
the same output, each with amplitude $q^{-2}$. Equation~\eqref{eq:z}
now gives the claim.
\end{proof}

For the plus product $T=1$ and $f_E=1/p$. In particular, extending
Lemma~\ref{lem:forest} to all edge sets would fail on this very
cycle.

\subsection{Completing both flags to a trace-preserving instrument}

We use the standard isotropic symmetry of a Bell vector
\cite{VW,CK}. A finite average works also for composite edge
dimensions. We give an explicit distribution.

\begin{lemma}[Finite averaging on an edge]\label{lem:twirl}
For every integer $q\ge2$ there is a finite distribution of unitaries
$V=U\otimes\overline U$ on one edge such that, with $P=\lvert \Phi_q\rangle\!\langle \Phi_q\rvert$,
\begin{equation}\label{eq:twirl}
 \mathbb{E}_V[V^\dagger H V]
   =\operatorname{Tr}(PH)P+\frac{\operatorname{Tr}((\mathbf{1}-P)H)}{q^2-1}(\mathbf{1}-P)
\end{equation}
for every operator $H$ on the edge. Every $V$ fixes $\lvert \Phi_q\rangle$.
\end{lemma}
\begin{proof}
Identify the two-end vector space with the space of $q\times q$
matrices by $\operatorname{vec}(M)=\sum_{a,b}M_{ab}\lvert a,b\rangle$.
Then $V$ acts by $M\mapsto UMU^\dagger$ and the Bell vector
corresponds to $\mathbf{1}/\sqrt q$. Let $Q$ and $R$ project onto the
vectorizations of traceless diagonal and off-diagonal matrices,
respectively. Thus $P+Q+R=\mathbf{1}$.

First average over monomial unitaries given by a uniform permutation
and independent uniform diagonal cube roots of unity. Each
off-diagonal matrix unit transforms under the diagonal subgroup
by a distinct nontrivial character. The phase average therefore
eliminates couplings between distinct such units and between
them and the diagonal subspace. Permutations equalize the
off-diagonal weights by transitivity on ordered pairs of distinct
indices. On the diagonal subspace the averaged operator has entries
in the basis $\{\lvert a,a\rangle\}$ that depend only on whether the
indices coincide. Thus the average projects onto the span of
$P,Q,R$.

Between two independent such averages insert the identity with
probability $1/(q+1)$ and the discrete Fourier matrix of order $q$
with probability $q/(q+1)$. Conjugation by the Fourier matrix
or its adjoint sends each traceless diagonal matrix to one with
zero diagonal, since every entry has modulus $1/\sqrt q$.
Consequently the Fourier choice followed by the last monomial
average sends $Q$ to $R/q$, by the ranks $q-1$ and $q(q-1)$.
The mixture sends $Q$ to $(Q+R)/(q+1)$, fixes $P$ and sends
$R$ to $q(Q+R)/(q+1)$ by unitality. Trace preservation now
gives \eqref{eq:twirl}.
\end{proof}

Apply the averages independently to the four edges. Each resulting
unitary $V_j$ is a product across parties, since it acts separately
on the ends of each edge. Write $t_j$ for its probability. The
average maps an input operator into the span of the $16$ products
of $P_e$ and $\mathbf{1}_e-P_e$. Equivalently, this span has basis
$\{\omega_R:R\subseteq E\}$, since $P_e$ and $\mathbf{1}_e/q^2$ are
linearly independent on each edge. Every $\omega_R$ is fixed by
every $V_j$.

\begin{proposition}\label{prop:attain}
A separable instrument with finitely many product Kraus operators
has exact success probability $s_\ast$.
\end{proposition}
\begin{proof}
Let
\[
     \alpha=\frac{q^2-1}{q^2-1/p},\qquad
     B=N^2\bigl(\alpha\rho^++(1-\alpha)\rho^-\bigr).
\]
By \eqref{eq:twotests}, $\operatorname{Tr}(\omega_R B)=1$ for every $R$,
including $E$, since $\alpha/p+(1-\alpha)q^2=1$.
The averaged operator $\sum_j t_j V_j^\dagger B V_j$ has the same
tests as $\mathbf{1}$. Their difference belongs to the span of the tests
and is Hilbert--Schmidt orthogonal to that span, so the difference
vanishes. It follows that the products
\begin{equation}\label{eq:kraus}
  K_{+,j}=N\sqrt{\alpha t_j}\,W^+ V_j,\qquad
  K_{-,j}=N\sqrt{(1-\alpha)t_j}\,W^- V_j
\end{equation}
satisfy $\sum_{\pm,j}K_{\pm,j}^\dagger K_{\pm,j}=\mathbf{1}$.
Every $V_j$ fixes the actual input. Each plus outcome therefore
produces a multiple of $\lvert G\rangle$, and its probability is
$\alpha t_j/p$. The total is $\alpha/p=s_\ast$.
\end{proof}

The coefficient $\alpha$ is the success probability on the
maximally mixed input. At $p=2$ it equals $30/31$, whereas
success on $\Omega$ has probability $15/31$. Sampling $j$ alone
does not implement the two filters by LOCC.

It is important that only the tables were multiplied. The
completion in \eqref{eq:kraus} uses one failure flag and the
full edge dimension $q$. For example, at $p=4$ two separately
completed binary instruments with both successes required give
$(15/31)^2$, strictly less than $s_\ast=85/341$.

\subsection{A finite-round LOCC protocol}\label{sub:locclower}

Use the same factorization as in Lemma~\ref{lem:table}. Parties
$A,B,C$ act in that order. Each measures the vector of residuals
in its row below, one component per factor. The measurement
projects onto entire level sets. Both ends of the indicated edge
then subtract the announced value from the indicated coordinate
in the additive group of the field. Each entry gives the residual
and, after the comma, the coordinate to translate.
\begin{equation}\label{eq:protocol}
\begin{array}{ccll}
\toprule
\text{Party}&\text{Edge}&\text{Odd factor}&\text{Binary factor}\\
\midrule
 A&AB& z-t^2-ut+a_0/4,\quad z
       &t+u+a_0+a_0z,\quad t\\
 B&BD& d_0-4z-4vt,\quad d_0
       &t+v+b_0z,\quad v\\
 C&DC& h_0-w^2-uw-((1-\xi)u^2-\xi a_0)/4,\quad h_0
       &w+1+u+a_0c_0,\quad w\\
\bottomrule
\end{array}
\end{equation}
In particular $b_0,c_0$ stay fixed in the binary corrections.
Each translation enforces the corresponding equation and preserves
the earlier ones. For any specified outcomes the inverse translations
in reverse order give a bijection from assignments satisfying the
three corrected equations to the original branch. In an odd factor
$u,a_0,v,t,w$ are free and determine $z,d_0,h_0$. In a binary
factor $u,a_0,z,b_0,c_0$ are free and determine $t,v,w$. Thus
after every history the corrected state is the same uniform
superposition of $p^5$ assignments.

Party $D$ projects onto its kept pairs and announces success
on acceptance. Lemma~\ref{lem:table} leaves $p^3$ assignments.
Each party then relabels its kept pairs by $\lambda\in\Lambda$,
producing $\lvert G\rangle$ with probability $p^3/p^5=p^{-2}$.
Fixed local output states suffice on failure.

\subsection{Optimal continuation after the three measurements}
\label{sub:prefix}

\begin{proposition}\label{prop:prefix}
After the three measurements and corrections in \eqref{eq:protocol},
the maximum conditional probability of exact success over all
separable continuations is $p^{-2}$ for every history.
\end{proposition}

\begin{proof}
Write $e\sim\alpha$ when inputs $e=(J,Y)$ at $D$ and $\alpha=(I,X)$
at $A$ together satisfy the first three equations. We count the
neighbors $\alpha$ of each $e$.

In an odd factor set
\[
 m=4h_0+4\xi vw+(\xi^2-\xi)v^2-\xi d_0.
\]
For fixed $J,Y$, choose $u,t$. The equations at $C,B$ fix $a_0,z$,
respectively, and the equation at $A$ becomes
\begin{equation}\label{eq:norm}
 m=(2w+u+\xi v)^2-\xi(2t+u+v)^2 .
\end{equation}
The two affine coordinates on the right vary bijectively over
$\mathbb{F}_k^2$. This form is the norm from $\mathbb{F}_{k^2}$ to $\mathbb{F}_k$ in the
basis $1,\sqrt{\xi}$. Only zero has norm zero, and every nonzero
value has $k+1$ preimages since the norm on the cyclic multiplicative
group is the $(k+1)$st power map. In a binary factor put
$m=w+v+b_0+b_0c_0$. Given $J,Y$, choosing $a_0,z$ fixes $u,t$
by $C,B$. The equation at $A$ reads
\[
 m=1+(a_0+b_0)(1+z+c_0).
\]
There is one solution for $m=0$ and three for $m=1$. These counts
multiply over the factors, and $D$ keeps exactly the inputs for
which every component $m$ vanishes.

Write $\lvert \psi\rangle$ for the corrected state. Fix a product Kraus
operator $K$ on the success branch with $K\lvert \psi\rangle\ne0$.
By positivity, each such vector lies on the target line.
The state $\lvert \psi\rangle$ is supported at $A,B,C$ on their
respective $L$-dimensional kept spaces. The three maps must be
invertible there by the local ranks of $\lvert G\rangle$. Apply the map
$M$ at $D$ first. The other maps preserve all Schmidt ranks.
Across $AD\mid BC$ each assignment has a distinct $BC$ label,
since $B,C$ see all four edges. Up to a common factor the columns
on the $AD$ side are $\lvert \alpha\rangle\otimes M\lvert e\rangle$ for $e\sim\alpha$.
Grouping them by the $L$ orthogonal kept inputs $\alpha$ gives
\begin{equation}\label{eq:columns}
 L=\sum_{\alpha}\dim V_\alpha,\qquad
 V_\alpha=\operatorname{span}\{M\lvert e\rangle:e\sim\alpha\}.
\end{equation}
Indeed the spaces $\lvert \alpha\rangle\otimes V_\alpha$ are mutually
orthogonal. All $V_\alpha$ are nonzero by the local rank at $A$,
so each is a line. At $D$ the local rank is
$\dim(\sum_\alpha V_\alpha)=L$, so the lines are linearly
independent. If $e$ has two neighbors, $M\lvert e\rangle$ belongs to two
distinct lines and must vanish.

Let $\Pi$ project onto the kept pairs at $D$ and act as the
identity elsewhere. We have shown that $K=K\Pi$ for every
contributing operator. Let $H_+$ be the sum of $K^\dagger K$ over
these operators only. Those annihilating $\lvert \psi\rangle$ contribute
zero probability and need not satisfy the support identity.
Trace preservation gives $H_+\le\mathbf{1}$, so
\[
  \langle \psi\rvert H_+\lvert \psi\rangle
  =\langle \psi\rvert\Pi H_+\Pi\lvert \psi\rangle
  \le\langle \psi\rvert\Pi\lvert \psi\rangle=\frac{p^3}{p^5}=p^{-2}.
\]
The last equality counts the compatible assignments in the
corrected superposition. On the maximally mixed input the same
projector would have weight $p^3/p^4=p^{-1}$.
Section~\ref{sub:locclower} attains the conditional bound.
\end{proof}

For a single factor of order $k$, measuring $m$ at $D$ gives $k^3$
inputs there per value. Every nonzero value has probability
$(k+1)/k^2$ and Schmidt rank $k^3(k+1)$ across $AD\mid BC$,
since both sides distinguish the assignments. No such branch can yield $\lvert G\rangle$
exactly with positive probability. Proposition~\ref{prop:prefix} rules out a gain
even if $D$ keeps them coherent.

\section{What equality forces on every record}\label{sec:rigidity}

We now remove the finite-field construction from consideration and
look at \emph{any} separable instrument attaining $s_\ast$. The
argument uses the two equalities obtained by testing a path and
the empty forest. The first alone would leave nonunitary changes of
basis on the edges unconstrained.

\begin{theorem}[Structure at equality]\label{thm:rigid}
Suppose a separable instrument has $\ell=0$ and $s=s_\ast$.
In every product Kraus refinement of the two flags, each nonzero
record has the following properties, with the normalizations
of \eqref{eq:rho}.
\begin{enumerate}
 \item On failure, $f=q^2$. At party $i$ all nonzero output rows
 are proportional to a common $U_i/\sqrt q$ with $U_i$ unitary.
 The ordered product $U_1U_2U_3U_4$ is a scalar multiple of $\mathbf{1}$.
 Each $\rho_i$ is a pure maximally entangled projection on the two
 local input legs.
 \item On success, $f=1/p$. At each party the $L$ rows, multiplied
 by $\sqrt L$, are orthonormal product vectors across its two
 input legs. Thus $\rho_i=\Pi_i/L$, where $\Pi_i$ is a rank-$L$
 projection admitting an orthonormal product basis.
 \item For either flag, tracing out either leg of $\rho_i$ gives
 $\mathbf{1}/q$. The failure probability on the maximally mixed input is
 \begin{equation}\label{eq:bstar}
    b_\ast=\frac{1-s_\ast}{q^2}=\frac{p-1}{p q^2-1}.
 \end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}
Fix a product refinement. All its nonzero records have positive
reference weight. As $\ell=\mathbb{E}[Sj]=0$, every successful output
vector is collinear with $\lvert G\rangle$, possibly zero. Equation
\eqref{eq:budget} is tight for every choice of the omitted edge.
Consequently $y=pf$ on success and $y=x$ on failure.

\smallskip\noindent
\emph{Failure and the second equality.}
We first show $f\le q^2$ on failure. We can assume $f>0$ for this
step. By \eqref{eq:A} every matrix product $M(\mathbf u)$ is scalar.
Choose a tuple with nonzero trace. All four factors in it are
invertible. Varying any one output index while holding the other
three fixed shows that every row at that party is proportional to
the selected row. Thus $M_{iu}=c_{iu}D_i$, where
$\sum_u|c_{iu}|^2=1$, $\lVert D_i\rVert_{\mathrm F}=1$ and $D_1D_2D_3D_4=\beta\mathbf{1}$.
By the geometric and quadratic mean inequality on singular values,
\[
     |\beta|=\prod_i|\det D_i|^{1/q}\le q^{-2},\qquad
     f=q^4|q\beta|^2\le q^2 .
\]
Equality requires all $D_i$ to be normalized unitaries. The
condition that their product be scalar alone allows individually
normalized $D,D^{-1},\mathbf{1},\mathbf{1}$ with any invertible $D$.

On success, $pf=T\le1$. The empty-forest average therefore gives
\[
    1=\mathbb{E} f_\varnothing\ge \mathbb{E}[Spf+Ff/q^2]
        =ps_\ast+(1-s_\ast)/q^2=1 .
\]
Both bounds hold pointwise with equality. This excludes all records
with $f=0$ and proves the failure assertion, including the
compatibility of the unitaries. In passing from rows to effects
one conjugates the vectorized row, which preserves maximal
entanglement. The formula for $b_\ast$ follows from \eqref{eq:test}.

\smallskip\noindent
\emph{The success rows.}
Here $T=1$, so \eqref{eq:A} implies $A_i=1$. Since
$\sum_u\lVert M_{iu}\rVert_{\mathrm F}^2=1$, every nonzero row has matrix rank one.
Write $w_{iu}=\lVert M_{iu}\rVert_{\mathrm F}^2$. The absolute value of each correct
amplitude is $L^{-2}$ by exactness and $f=1/p$. Thus
\[
       L^{-4}\le\prod_i w_{iu}\quad\text{for every }u,\qquad
       \prod_{u=1}^L w_{iu}\le L^{-L}\quad\text{for every }i .
\]
Multiplying the first inequalities over $u$ and the second over $i$
forces equality throughout. Hence $w_{iu}=1/L$ and we can write
\[
      M_{iu}=L^{-1/2}a_{iu}b_{iu}^{\mathsf T},
      \qquad \lVert a_{iu}\rVert=\lVert b_{iu}\rVert=1 .
\]
Indices of parties are read cyclically. For a fixed $u$, equality
in the diagonal amplitude requires
$\lvert b_{iu}^{\mathsf T}a_{i+1,u}\rvert=1$ at every edge. In particular
the two unit vectors are complex conjugates up to phase.

Change only the output at party $i$ from $u$ to $v\ne u$.
By these edge relations the magnitude of the resulting amplitude
is
\[
   L^{-2}\lvert \langle a_{iu},a_{iv}\rangle
                    \langle b_{iu},b_{iv}\rangle\rvert.
\]
Exactness makes this amplitude zero. This proves orthogonality
within each party. The off-diagonal output condition is essential
for this conclusion.

\smallskip\noindent
\emph{Single-leg marginals.}
On a successful record the reductions at the two ends of any edge
$e$ are complex conjugates, by the matching just proved and the
uniform row weights. Calling one reduction $\tau$, we get
$f_{\{e\}}=q\operatorname{Tr}(\tau^2)\ge1$. On failure both reductions are
maximally mixed and $f_{\{e\}}=1$. The average
$\mathbb{E} f_{\{e\}}=1$ forces equality on every record. Hence each
$\tau=\mathbf{1}/q$.
\end{proof}

The proof also applies to any finite probability distribution on
normalized tuples and flags satisfying \eqref{eq:mean}, $s=s_\ast$
and $\ell=0$. Conversely, every such distribution defines an
instrument by scaling its products by $N$ times the square root
of their weights. For a measure-valued refinement, the same
nonnegative equalities hold almost everywhere.

\begin{remark}
The diagonal amplitudes alone would allow repeated rows. For
example, number the labels from $0$ to $L-1$ and take at every
party $M_{iu}=L^{-1/2}E_{jj}$, with $j=u\bmod q$ and $E_{jj}$ a
matrix unit. Then $T=1$ and every common-label amplitude is
$L^{-2}$. For $p=3$ there are $9\cdot3^4=729$ nonzero output
tuples, of which only $27$ are correct. This illustrates why a
proof about optimal records needs the entire success output.
\end{remark}

\section{A product constraint on communication histories}\label{sec:path}

In this section we give a qualitative proof of strict separation.
It explains the role of the two local structures in
Theorem~\ref{thm:rigid}. Section~\ref{sec:quant} will give an
independent quantitative proof using the same elementary fact
about LOCC trees.

\subsection{Conditioning on a prefix}

Represent a finite-round protocol as a tree, refining local
instruments into single Kraus outcomes and keeping the classical
history. Operations on different parties in a simultaneous step
can be ordered, with subsequent choices ignoring the extra history
when appropriate. Private random choices can be retained as local
outcomes. Coherent local memory is carried along until discarded,
at which point the partial trace can be refined in a local basis.
The final two reported outcomes are a coarse graining of the leaves.

We use the finite-dimensional LOCC convention of \cite{CLMOW}.
For fixed round count and a finite number of reported outcomes
one can take a finite tree \cite[Theorem~2]{CLMOW}. Different
input and output dimensions can be accommodated by local
embeddings into a common larger space, extending the input maps
by a fixed preparation on the unused subspace and decoding the
outputs locally. Restricting back to the given inputs preserves
all the effects used below. No bound uniform over protocols on
the number of rounds or the local workspace is used.

For a prefix $v$ of nonzero reference probability let $K_v$ be
its cumulative product map from the original input. Define
$\rho_v=K_v^\dagger K_v/\lVert K_v\rVert_{\mathrm F}^2$ and let $\mu_v$ be the
conditional law of terminal records under the maximally mixed
input. Trace preservation of the continuation gives
\begin{equation}\label{eq:prefix}
 \sum_{\lambda\text{ below }v}K_\lambda^\dagger K_\lambda
   =K_v^\dagger K_v,\qquad
 \mathbb{E}_{\mu_v}\rho=\rho_v .
\end{equation}
Indeed the conditional weights are
$\lVert K_\lambda\rVert_{\mathrm F}^2/\lVert K_v\rVert_{\mathrm F}^2$. The mean effect is a product.
A child differs from its parent in just one local map, so
\emph{every} convex mixture of their conditional laws also has
a product mean effect. The normalized effects of the three other
parties are the same at both endpoints. No intermediate measurement
needs to implement this mixture.

\begin{lemma}[Crossing a conditional probability]\label{lem:cross}
Let $\eta\ge0$ be a function of a normalized terminal record and
its flag. Suppose that for some $0<r<1$ and $c>0$, every finite
law $\mu$ of such records satisfying
\begin{equation}\label{eq:mix}
    \mathbb{E}_\mu\rho=\bigotimes_i \mathbb{E}_\mu\rho_i,\qquad
    \mathbb{E}_\mu F=r
\end{equation}
has $\mathbb{E}_\mu\eta\ge c$. For a finite-round LOCC protocol write
$b=\mathbb{E} F$ for the reference probability of failure. If $b\le r$,
then $\mathbb{E}\eta\ge cb$.
\end{lemma}
\begin{proof}
Along a path ending in failure the conditional probability
$\mathbb{E}_{\mu_v}F$ starts at $b$ and ends at one. At some vertex, or
on a convex interpolation along some edge, it equals $r$.
By \eqref{eq:prefix} this interpolated law satisfies
\eqref{eq:mix}. Its mean of $\eta$ is at least $c$. Linearity
forces at least one of the two actual vertices to have conditional
mean at least $c$, even if the probability jumped over $r$.

Stop each path at the first vertex with this property if one
exists. The stopped subtrees are disjoint and cover all failure
leaves. Their total reference mass is at least $b$. Summing their
contributions and using $\eta\ge0$ on the remaining leaves proves
the assertion.
\end{proof}

\subsection{Independent sampling at the four parties}

Consider a law with product mean as in the first part of
\eqref{eq:mix}. One can either draw a single record and take all
four of its local effects, or draw a separate record independently
for each party and take just that party's effect. The mean tensor
product is identical in the two procedures. Thus every linear
test of the overall effect has the same mean. The local effects
in the original law need not be statistically independent.

\begin{lemma}\label{lem:exactcross}
Suppose every record satisfies the conclusions of
Theorem~\ref{thm:rigid} concerning its own flag and single-leg
marginals, and the mean effect is a product. If $b=\mathbb{E}_\mu F$, then
\begin{equation}\label{eq:impossible}
   b+\frac{1-b}{p q^2}\ \le\ b^4+\frac{1-b^4}{L}.
\end{equation}
In particular $b=1/2$ is impossible (see Fig.~\ref{fig:cross} for $p=2$).
\end{lemma}
\begin{proof}
The left side equals the mean of $x=f/q^2$ on the original
records. Compute the same mean by independent sampling. If all
four sampled flags are failures, the single-party effects are
maximally entangled. The bound $\lvert \operatorname{Tr}(U_1U_2U_3U_4)\rvert\le q$
for unitaries gives $x\le1$, even though the four choices need
not be compatible. This event has probability $b^4$.

Otherwise a sampled success factor satisfies $\rho_i\le\mathbf{1}/L$.
In $x=q^6\operatorname{Tr}[\Omega(\bigotimes_i\rho_i)]$ replace that factor by
$\mathbf{1}/L$. Positivity can only increase the expression. Tracing out
that site leaves $\mathbf{1}/q$ at each neighboring end. On the resulting
three-site path the two outer sites have maximally mixed marginals
on their remaining legs. Contracting each against its Bell
projection leaves $\mathbf{1}/q^2$ on the corresponding leg of the middle
site, whose state has trace one. This gives
$x\le q^6q^{-2}q^{-4}/L=1/L$. This proves \eqref{eq:impossible}.
At $b=1/2$ the left side exceeds $1/2$ and the right side is at
most $1/16+15/(16\cdot8)=23/128$.
\end{proof}

\begin{figure}[tb]
\centering
\begin{tikzpicture}[x=8.4cm,y=3.8cm]
 \draw[black!60,thin] (0,1.06) -- (0,0) -- (1.03,0);
 \draw[black!17,thin] (0,1) -- (1,1) -- (1,0);
 \foreach \a/\b in {0/0,.5/{1/2},1/1} {
  \draw[black!60] (\a,.012)--(\a,-.012) node[below=2pt,font=\small] {$\b$};
 }
 \foreach \a/\b in {.5/{1/2},1/1} {
  \draw[black!60] (.006,\a)--(-.006,\a) node[left=2pt,font=\small] {$\b$};
 }
 \node[anchor=east,font=\small] at (-.035,.78) {$\mathbb E_\mu x$};
 \node[below=3pt,font=\small] at (1.08,0) {$b$};
 \draw[ink,line width=1.05pt] (0,{1/32})--(1,1);
 \draw[sea,line width=1.05pt,dashed,domain=0:1,samples=85]
      plot (\x,{(1+7*\x^4)/8});
 \draw[black!55,densely dotted] (.5,0)--(.5,{33/64});
 \fill[ink] (.5,{33/64}) circle (2.1pt)
    node[above left=1pt,font=\small,text=ink] {$33/64$};
 \fill[sea] (.5,{23/128}) circle (2.1pt)
    node[above left=1pt,font=\small,text=sea] {$23/128$};
 \draw[ink,line width=1pt] (1.08,.81)--(1.16,.81);
 \node[anchor=west,align=left,font=\small] at (1.18,.81)
      {Mean on the\\original records};
 \draw[sea,dashed,line width=1pt] (1.08,.46)--(1.16,.46);
 \node[anchor=west,align=left,font=\small] at (1.18,.46)
      {Upper bound after\\independent sampling};
\end{tikzpicture}
\caption{The product constraint for $p=2$. The original records
require the mean of $x$ in \eqref{eq:xy} to equal
$b+(1-b)/32$ (solid line). A product mean effect bounds the same
quantity by $(1+7b^4)/8$ (dashed curve). At failure probability
$b=1/2$ the two conditions are incompatible}
\label{fig:cross}
\end{figure}

\subsection{A qualitative proof for the closure}

Here is a finite-dimensional way of passing from the last lemma to
a strict gap. Fix an integer $p\ge2$. Let $\mathcal R$ be the
compact space of four unit-Frobenius local matrices and a flag.
Let $\mathcal R_\ast$ be the closed subset satisfying the pointwise
conditions of Theorem~\ref{thm:rigid}. For example, the failure
condition can be expressed using four unitaries and four unit
output vectors, a compact parameter set. The success conditions
on the rows and their reductions are closed equalities.
Use any Euclidean embedding of $\mathcal R$ that keeps the flags
distinct, and let $\eta_0$ be the distance to $\mathcal R_\ast$.

For finite probability laws on $\mathcal R$, the possible averages
of
\begin{equation}\label{eq:mom}
       (\rho,F,\eta_0,Sf,Sj)
\end{equation}
form a compact convex set. Indeed this is the convex hull of a
compact set in a finite-dimensional real vector space, so
Carath\'eodory's theorem applies. The subset with product first
coordinate and second coordinate $1/2$ is closed. On this subset
the third coordinate is bounded below by a positive constant
$c_0$, since zero would give a law supported on $\mathcal R_\ast$
contradicting Lemma~\ref{lem:exactcross}. Thus
Lemma~\ref{lem:cross} applies with $\eta_0$ and $r=1/2$.

If a sequence of finite-round protocols satisfied $s\to s_\ast$
and $\ell\to0$, take a convergent subsequence of the averages
in \eqref{eq:mom}. Its limit has a finite representing law,
with first coordinate $\mathbf{1}/N^2$ and last two coordinates
$s_\ast,0$. Theorem~\ref{thm:rigid} forces $b\to b_\ast>0$ and
$\mathbb{E}\eta_0\to0$ along this subsequence. Since $b_\ast<1/2$, we have
$b\le1/2$ eventually along it. The bound $\mathbb{E}\eta_0\ge c_0 b$
then gives a contradiction. In finite dimension the set of
all two-outcome instruments is compact, as is the closed subset
$\overline{\mathrm{LOCC}}$. Exactness is closed, so the exact maximum over
$\overline{\mathrm{LOCC}}$ is strictly below $s_\ast$. This reasoning never chooses
a Kraus representation common to the protocols in the sequence.

\section{A quantitative bound uniform in the protocol}\label{sec:quant}

We next prove \eqref{eq:sep-functional} for every integer $p\ge2$.
We use the forest estimates of Section~\ref{sec:upper} and the
crossing lemma, without assuming exactness, a description of
optimal records, or the existence of an optimal protocol. On
success the quantity $A_i$ controls approximation by rank-one
rows. On failure the determinant of a row will control its
approximation by a normalized unitary. These two estimates give
an explicit cost of crossing a conditional failure probability
close to one.

\subsection{A determinant bound on failure}

\begin{lemma}\label{lem:det}
For $q\ge4$ and any complex $q\times q$ matrix $M$, write
$\beta=\operatorname{Tr} M/q$ and $D=M-\beta\mathbf{1}$. Then
\begin{equation}\label{eq:det}
       |\beta|^2\le|\det M|^{2/q}+\lVert D\rVert_{\mathrm F}^2 .
\end{equation}
\end{lemma}

A stronger inequality follows from the $G$-concurrence bound
of Sent\'is et al.\ \cite[Eqs.~(5) and (8)]{Sentis}. For the
normalized vectorization of nonzero $M$, the pure-state
$G$-concurrence is $q|\det M|^{2/q}/\lVert M\rVert_{\mathrm F}^2$, and the squared
overlap with $\lvert \Phi_q\rangle$ is $F_0=|\operatorname{Tr} M|^2/(q\lVert M\rVert_{\mathrm F}^2)$.
Their lower bound $qF_0-(q-1)$ on the concurrence gives
\eqref{eq:det} with coefficient $1-1/q$ on $\lVert D\rVert_{\mathrm F}^2$. We include
an elementary proof of the weaker form for the dimensions used
here.

\begin{proof}
We may assume $\lVert D\rVert_{\mathrm F}<|\beta|$. Put
$v=\lVert D\rVert_{\mathrm F}^2/|\beta|^2<1$, and let $z_1,\ldots,z_q$ be the eigenvalues
of $D/\beta$, with multiplicities. Schur triangularization gives
$\sum_j|z_j|^2\le v$. As $\sum_j z_j=0$, Cauchy--Schwarz applied
to the other $q-1$ eigenvalues gives $|z_j|\le t=\sqrt{1-1/q}<1$.
In the power series for $\log(1+z_j)$ the linear terms sum to zero.
Use $\sum_j|z_j|^k\le vt^{k-2}$ for $k\ge2$. Bounding the terms
of orders two through five by $v/k$ and the rest by a geometric
series gives, with natural logarithms,
\begin{align*}
 \frac2q\log|\det(M/\beta)|
 &\ge-\frac{2v}{q}\left(\frac{77}{60}+
                              \frac{t^4}{6(1-t)}\right)\\
 &=-v\left(\frac{77}{30q}+\frac{t^4(1+t)}{3}\right)\ge-v.
\end{align*}
Indeed, with $y=1/q$ and $t\le1-y/2$, the coefficient is at most
$77y/30+(1-y)^2(2-y/2)/3$. This polynomial is increasing on
$[0,1/4]$ and its value at $1/4$ is $77/120+45/128<1$.
Exponentiating and using $\exp(-v)\ge1-v$ gives \eqref{eq:det}.
\end{proof}

For every normalized record set
\[
    B_i=q\sum_{u=1}^L|\det M_{iu}|^{2/q}.
\]
The geometric mean of the squared singular values is at most their
arithmetic mean, so $0\le B_i\le1$. Apply Lemma~\ref{lem:det} to
each product $M(\mathbf u)$ in \eqref{eq:trace}. Since
$x=q^4\sum_{\mathbf u}|\operatorname{Tr}(M(\mathbf u))/q|^2$, multiplicativity
of determinants and \eqref{eq:A} give
\begin{equation}\label{eq:localdet}
       x\le\prod_{i=1}^4 B_i+qh .
\end{equation}
The sum over all physical tuples factors into four independent
sums in the determinant term. No simultaneous singular vector
basis is required.

\subsection{From a global deficit to local errors}

Use the same omitted edge $e$ throughout. For a normalized
record define
\begin{equation}\label{eq:eta}
 \eta =
 \begin{cases}
  1-\min_i A_i, & S=1,\\[2pt]
  \max\{0,1-x,1-\prod_i B_i\}, & F=1 .
 \end{cases}
\end{equation}
In particular $0\le\eta\le1$. The available deficit in the
three-edge test is
\begin{equation}\label{eq:deficit}
 d=1-\overline T-\frac{1-s}{q^2}
   =a(s_\ast-s)+(ps-\overline T),\qquad a=p-q^{-2}.
\end{equation}
All expectations in the next lemma refer to the complete
instrument.

\begin{lemma}\label{lem:eta}
For any separable instrument, with $b=\mathbb{E} F$,
\begin{align}
 0\le \mathbb{E}[Fh]&\le d\le a(s_\ast-s)+3p\ell,\label{eq:d}\\
 \mathbb{E}\eta&\le (1+q)d,\label{eq:meaneta}\\
 (1-s)/q^2-qd&\le b\le 1-\overline T .\label{eq:b}
\end{align}
\end{lemma}
\begin{proof}
Use $\mathbb{E} y=1$ to write $d=\mathbb{E}[S(y-T)+Fh]$. This gives the
lower bounds in \eqref{eq:d}, and \eqref{eq:T} gives the upper
bound. On success \eqref{eq:A} implies $\eta\le1-T$.
On failure \eqref{eq:localdet} gives
$\eta\le 1-x+qh$, since the latter expression is at least
$1-\prod_i B_i\ge0$. Hence
\[
 \mathbb{E}\eta\le \mathbb{E}[S(1-T)+F(1-x)]+q\mathbb{E}[Fh]=d+q\mathbb{E}[Fh].
\]
Finally, $(1-s)/q^2=\mathbb{E}[Fx]\le b+q\mathbb{E}[Fh]$ by
\eqref{eq:localdet}, and $\overline T\le1-b$ since $T\le1$.
\end{proof}

\subsection{Quantifying the product constraint}

Use a conditional failure probability $r$ close to one. Set
$z=1/16$ for $p=2$ and $z=1/q$ for $p\ge3$. Put
\begin{equation}\label{eq:H}
 r=1-z,\qquad
 H=\begin{cases}
  2917/32768,& p=2,\\
  3z-21z^2+32z^3-19z^4+4z^5,&p\ge3,
 \end{cases}
 \qquad c=\frac{H^2}{1024}.
\end{equation}
In both cases $0<H<3/q$. For $0<z\le1/9$ this follows from
$3-21z>0$, $32-19z+4z^2>0$ and $21-32z+19z^2-4z^3>0$.

\begin{lemma}\label{lem:quantcross}
Every finite law $\mu$ of normalized records satisfying
\eqref{eq:mix} at the value of $r$ in \eqref{eq:H} obeys
$\mathbb{E}_\mu\eta\ge c$ for the function in \eqref{eq:eta}.
\end{lemma}

\begin{proof}
Write $d_\mu=\mathbb{E}_\mu\eta$. The original law immediately gives
\begin{equation}\label{eq:rbound}
  \mathbb{E}_\mu x\ge\mathbb{E}_\mu[Fx]\ge r-d_\mu .
\end{equation}
We bound the same mean from above by sampling independently at
the four parties. At party $i$, draw a record from $\mu$, keep
its flag, and choose one local row $u$ with probability
$w_{iu}=\lVert M_{iu}\rVert_{\mathrm F}^2$. Take $X_i=M_{iu}/\sqrt{w_{iu}}$.
Rows of zero weight are never drawn. The mean projection onto
$\overline{\operatorname{vec}(X_i)}$ is $\mathbb{E}_\mu\rho_i$. By the first identity
in \eqref{eq:mix} and the contraction formula \eqref{eq:trace},
\begin{equation}\label{eq:ind}
     \mathbb{E}_\mu x=q^2\mathbb{E}_{\rm ind}
       \lvert \operatorname{Tr}(X_1X_2X_3X_4)\rvert^2 .
\end{equation}
Here the independent flag at a party indicates which kind of
row approximation to use at that party.

\smallskip\noindent
\emph{Replacing the rows.}
Write $X_i=Y_i+R_i$. For a success flag let $Y_i$ be a best
rank-one approximation in Frobenius norm. Conditional on the
record, the mean of $\lVert R_i\rVert_{\mathrm F}^2$ over the row choice is
$1-A_i\le\eta$. For a failure flag take
$Y_i=U_i/\sqrt q$ with $U_i$ the unitary factor in a polar
decomposition of $X_i$, extended on the kernel if needed.
Writing $\lVert \cdot\rVert_\ast$ for the sum of the singular values,
we get
\begin{equation}\label{eq:pol}
 \lVert R_i\rVert_{\mathrm F}^2=2-2\lVert X_i\rVert_\ast/\sqrt q
       \le 2(1-q|\det X_i|^{2/q}).
\end{equation}
Indeed, $\lVert X_i\rVert_\ast/\sqrt q\ge\sqrt q|\det X_i|^{1/q}$
by the arithmetic and geometric mean inequality, and the latter
number lies in $[0,1]$. Averaging \eqref{eq:pol} over the row
gives at most $2(1-B_i)\le2\eta$, using homogeneity of the
determinant. Thus, with $t_0=\sqrt{2d_\mu}$ and
$u_0=\sqrt{r/q+1-r}$,
\begin{equation}\label{eq:rowavg}
 \mathbb{E}_{\rm ind}\lVert R_i\rVert_{\mathrm F}^2\le t_0^2,\qquad
 \lVert Y_i\rVert_{\mathrm F}\le1,\qquad
 \mathbb{E}_{\rm ind}\lVert Y_i\rVert_{\mathrm{op}}^2\le u_0^2\le 2/q .
\end{equation}

\smallskip\noindent
\emph{The term with no remainder.}
If all four flags are failures, then
$q^2|\operatorname{Tr}(Y_1Y_2Y_3Y_4)|^2\le1$ by the unitary trace bound.
If exactly $k\ge1$ flags are successes, use the trace norm of
one rank-one factor, at most one, and the operator norms of the
other three. The $4-k$ normalized unitaries contribute
$q^{-(4-k)/2}$ before squaring. The resulting bound is $q^{k-2}$.
Independence of the flags therefore gives
\begin{align}
 q^2\mathbb{E}_{\rm ind}|\operatorname{Tr}(Y_1Y_2Y_3Y_4)|^2&\le P,\notag\\
 P&=r^4+4r^3z/q+6r^2z^2+4qrz^3+q^2z^4.\label{eq:P}
\end{align}
Substitution gives $r-P=H$. A high failure probability suppresses
draws with many rank-one factors, even without orthogonality or
uniform single-leg marginals. For $q=4$, taking $z=1/q$ would
give $P>r$. The smaller $z$ in \eqref{eq:H} keeps $P<r$.

\smallskip\noindent
\emph{The remainder terms.}
In the trace of four matrices, one may bound any two factors by
their Frobenius norms and the others by their operator norms,
by Schatten H\"older. For terms with just one remainder, use
Frobenius norms for that remainder and one $Y$. For terms with
two or more remainders use Frobenius norms for two of them and
$\lVert R_i\rVert_{\mathrm{op}}\le\lVert R_i\rVert_{\mathrm F}$ for any others. The bounds on different
parties are independent. Applying the triangle inequality in
$L^2$ to the $16$ terms in \eqref{eq:ind}, with
\eqref{eq:rowavg} and \eqref{eq:P}, gives
\begin{equation}\label{eq:L2}
 \sqrt{\mathbb{E}_\mu x}\le\sqrt P+
 q\big(4u_0^2t_0+6u_0^2t_0^2+4u_0t_0^3+t_0^4\big).
\end{equation}
If $t_0>1/q$ then $d_\mu>1/(2q^2)>c$. Otherwise the second
term is at most $10t_0$. Indeed its coefficient after factoring
out $t_0$ is bounded by
\[
 4qu_0^2+6u_0^2+4u_0/q+1/q^2 .
\]
For $q=4$ this is below $8$ since $u_0^2=19/64$. For $q\ge9$
it is at most $8+12/q+4\sqrt{2/q}/q+1/q^2<10$.
Combining \eqref{eq:rbound} and \eqref{eq:L2} yields
\[
   \sqrt r\le\sqrt{\mathbb{E}_\mu x}+\sqrt{d_\mu}
   \le \sqrt P+(1+10\sqrt2)\sqrt{d_\mu}
   \le \sqrt P+16\sqrt{d_\mu}.
\]
Since $\sqrt r+\sqrt P\le2$, this gives $H\le32\sqrt{d_\mu}$,
as claimed.
\end{proof}

\subsection{The separating functional}

With $a$ as in \eqref{eq:deficit}, $b_\ast$ as in \eqref{eq:bstar}
and $c$ as in \eqref{eq:H}, the constant in the main theorem is
\begin{equation}\label{eq:nu}
    D_0=1+q+qc,\qquad
    \nu(p)=\frac{c\,b_\ast}{aD_0}
           =\frac{c(p-1)}{(p-q^{-2})(1+q+qc)(p q^2-1)}>0 .
\end{equation}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:main}]
Consider any finite-round protocol. If $b\le r$, apply
Lemmas~\ref{lem:cross} and \ref{lem:quantcross} and then the
bounds of Lemma~\ref{lem:eta}. They give
\[
       (1+q)d\ge \mathbb{E}\eta\ge cb
          \ge c\left(\frac{1-s}{q^2}-qd\right).
\]
Thus $D_0d\ge c(1-s)/q^2$. Using \eqref{eq:d} and
$(1-s)/q^2=b_\ast+(s_\ast-s)/q^2$ yields
\begin{equation}\label{eq:last}
  (aD_0-c/q^2)(s_\ast-s)+3pD_0\ell\ge cb_\ast .
\end{equation}
We have not imposed $s\le s_\ast$ for inexact outputs.
Since $a-c/(q^2D_0)>p-2/q^2>3p/4$, division by the positive
coefficient of $s_\ast-s$ gives
\[
    s-4\ell
       \le s-\frac{3pD_0}{aD_0-c/q^2}\ell
       \le s_\ast-\frac{cb_\ast}{aD_0-c/q^2}
       \le s_\ast-\nu(p).
\]

If $b>r$, then $ps-3p\ell\le\overline T\le1-b<1-r\le1/q$, so
$s-4\ell<1/(pq)$. This is stronger than required, since
$ps_\ast=1-b_\ast$, $b_\ast<q^{-2}$ and $p\nu(p)<2b_\ast$ imply
$p(s_\ast-\nu(p))>1-3/q^2>1/q$.

This proves \eqref{eq:sep-functional} for every finite-round
protocol. Its left side is a continuous linear functional of the
success map, so the same inequality holds on $\overline{\mathrm{LOCC}}$. Combining
it with Propositions~\ref{prop:upper} and \ref{prop:attain} and
the protocol of Section~\ref{sub:locclower} completes the proof.
\end{proof}

For qubits $b_\ast=1/31$, and for $p=3$ we have $b_\ast=1/121$
and $H=6799/59049$. Substitution gives
\begin{align*}
 \nu(2)&=\frac{34035556}{1320796519908249}>2.57\times10^{-8},\\
 \nu(3)&=\frac{416037609}{116168488412589602}>3.58\times10^{-9}.
\end{align*}
As $p\to\infty$ the threshold in \eqref{eq:H} gives $H\sim3p^{-2}$,
so squaring in the remainder estimate gives $c\sim(9/1024)p^{-4}$.
The reference failure weight contributes $b_\ast\sim p^{-4}$ and
the conversion from local errors to the global deficit contributes
$(aD_0)^{-1}\sim p^{-3}$. Thus
\begin{equation}\label{eq:scaling}
              \nu(p)\sim\frac{9}{1024}\,p^{-11}.
\end{equation}
This describes the certified lower bound on the gap. The scale of
the actual gap as the local dimension grows remains unknown.

The score $\operatorname{Tr}[(4\Gamma-3\mathbf{1})\sigma]$ gives weight $1$ to the
target and $-3$ to the orthogonal subspace. This output statistic
requires no joint measurement within the protocol.

\section{Discussion}\label{sec:discussion}

Replacing one edge by noise couples success and failure through
trace preservation and fixes the sharp separable bound. Sequential
implementation imposes a second constraint. After each classical
history, the conditional mean of the remaining effects under the
reference law must be a product. At intermediate failure
probabilities, independent sampling at the four sites is
incompatible with the local structures forced by equality.
The quantitative proof makes this obstruction uniform in the
number of rounds and stable under errors in the success output.

Can an adaptive LOCC protocol improve on $p^{-2}$? By
Proposition~\ref{prop:prefix}, any improvement requires a departure
from the three steps in \eqref{eq:protocol}. A sharper converse might exploit the
orthogonality between different output rows lost in \eqref{eq:L2}.
For longer cycles the forest comparison still applies. It remains
to determine which targets admit matching constructions and a
strict separation.

\section*{Statements and Declarations}

\noindent\textbf{Funding.} No funding was received for this work.

\smallskip\noindent\textbf{Competing interests.}
The author declares no competing interests.

\smallskip\noindent\textbf{Data availability.}
The article contains all constructions and proofs. The results
require no empirical data.

\smallskip\noindent\textbf{Use of artificial intelligence.}
The author used OpenAI's ChatGPT and Codex to assist with
mathematical derivations, verification code, and manuscript
preparation. The author takes full responsibility for the work.

\end{document}